\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\id}[1]{\texttt{#1}}
\title{From Euler factors to prime operators for rational elliptic curves in Lean 4}
\author{Xiru An}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We describe a Lean 4 formalization that takes the Euler data in OpenAI's
modularity theorem and obtains a single normalized cusp form whose
Fourier coefficients agree with Mathlib's elliptic curve arithmetic
function. The same form satisfies a pointwise eigenvalue equation at
every prime and gives a convergent Dirichlet series in the half-plane
of absolute convergence. The comparison includes the bad Euler factors.
\end{abstract}

\section{One witness for three identities}
Breuil, Conrad, Diamond and Taylor proved modularity for all elliptic
curves over $\Q$, building on Wiles and Taylor--Wiles \cite{bcdt}.
Our starting point is OpenAI's formal modularity theorem
\id{OAI.NumberTheory.RankCircuits.LT.modularity} \cite{oai}.
The purpose of this note is to explain the passage from its Euler data
to a statement formulated directly in terms of Mathlib's $L$-function
and cusp form definitions.

For a rational Weierstrass equation $E$ defining an elliptic curve,
let $c_E(n)$ be the complex image of the integer
\id{E.LFunction} at $n$. Write $a_n(f)$ for the $n$th coefficient of
\id{qExpansion 1 f}, using the width at infinity for $\Gamma_0(N)$.
For a prime $p$ define $d_p=p$ if $p\nmid N$ and $d_p=0$ otherwise.

\begin{theorem}[\id{JSP036.modularity}, \cite{code}]
For every such $E$ there exist a positive integer $N$ and a form
$f\in S_2(\Gamma_0(N))$ such that $a_1(f)=1$ and
$a_n(f)=c_E(n)$ for every integer $n\geq 0$.
For each prime $p$ and every $z$ in the upper half-plane,
\[
  \frac1p\sum_{b=0}^{p-1} f\left(\frac{z+b}{p}\right)
       +d_p f(pz)=a_p(f)f(z).
\]
For every $s\in\C$ with $\operatorname{Re}(s)>3/2$ the series
$\sum_{n\geq1}a_n(f)n^{-s}$ converges to \id{E.LSeries s}.
\end{theorem}

The Lean statement uses \id{HasSum} for the last assertion, with
Mathlib's zero term at index zero. Thus equality of the coefficients
alone would leave a summability obligation. The prime operator is
specified as a function on the upper half-plane. The theorem does not
identify $N$ with the conductor, assert newness at $N$, or construct
a modular parametrization.

\section{The coefficient comparison}
At $p$ write the local polynomial as $P_p(T)=1-t_pT+b_pT^2$.
The equation used to compute it must be minimal locally. In particular,
reducing the input equation as given can destroy the information at a
prime dividing the change of variables. The modules \id{Bridge} and
\id{Local} compare minimal models under compatible isomorphisms of
valuation rings and fraction fields. The comparison also applies in
residue characteristics two and three.

Let $u_{p,k}$ denote the coefficient of $T^k$ in $1/P_p(T)$. Comparing
coefficients in $P_p(T)\sum_{k\geq0}u_{p,k}T^k=1$ gives
\[
 u_{p,0}=1,\qquad u_{p,1}=t_p,\qquad
 u_{p,k+2}=t_pu_{p,k+1}-b_pu_{p,k}.
\]
For multiplicative reduction $P_p(T)=1-T$ or $1+T$, so this rule yields
$1$ or $(-1)^k$ at exponent $k$. At additive reduction $P_p(T)=1$
and every positive exponent contributes zero. These cases explain why
the quadratic coefficient cannot simply be set to $p$ everywhere.

In \id{Comparison.lean}, \id{LFunction\_eq\_coeff} identifies the
arithmetic function with the resulting Euler coefficients independently
of modularity. For $n>0$ the product of $u_{p,v_p(n)}$ has only finitely
many factors unequal to one, since these primes divide $n$. Index zero
is handled separately. In \id{Transfer.lean}, \id{match\_pp} applies
two-step induction to compare this recurrence with OpenAI's sequence
at a prime power. Then \id{match\_all} compares the products. An earlier
comparison also occurs in the private lemma \id{atlas\_coeff} of
OpenAI's \id{BSD/WeakBSD.lean} \cite{oai}. That module lies outside the
imports of this development.

\section{Recovering the operator}
Write $a_n=a_n(f)$. The level information in the imported theorem gives
$b_p=d_p$. Uniqueness of the Fourier coefficients of the supplied cusp
form and the prime-power recurrence now give, for $n\geq 1$,
\[
 a_{pn}+d_p
 \begin{cases}
 a_{n/p}&p\mid n,\\
 0&p\nmid n
 \end{cases}
 =a_p a_n.
\]
To see the analytic content of this equation, set $q=e^{2\pi i z}$.
Averaging the translates of a Fourier term of frequency $m$ introduces
$p^{-1}\sum_{b=0}^{p-1}e^{2\pi i mb/p}$. This vanishes unless $p\mid m$,
when it equals one. The average therefore has coefficient $a_{pn}$
at $q^n$. Dilation contributes only at multiples of $p$. Applying the
recurrence term by term gives the displayed operator identity.
The formal argument is \id{primeOperator\_eigen} in \id{Analytic.lean}.
Finally, \id{summable\_of\_modularity} transfers the upstream series
bound. Rewriting with the coefficient equality proves the \id{HasSum}
claim for this same $f$.

\section{Reproduction and scope of the checks}
Check out the repository in \cite{code} at its cited revision. With
Git, Bash, Python 3.9 or later and elan installed, run from its root
\begin{verbatim}
bash scripts/verify.sh
\end{verbatim}
The script stages the pinned OpenAI modules, obtains the Mathlib cache,
builds the project and runs its checks with Lean 4.34.1. The theorem
is in \id{lean/JSP036.lean}. The recorded axiom report in
\id{verification/check.log} lists \id{propext}, \id{Classical.choice}
and \id{Quot.sound} for the final theorem. The recorded replay checks
selected modules from their imports. The Lean toolchain, Mathlib cache
and imported results remain part of the verification context.

\paragraph{Use of AI.}
OpenAI Codex assisted extensively with the Lean development and its
checks and drafted this exposition from the public repository. The Lean
checks concern the formal declarations. They do not certify this prose.

\end{document}